\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=29mm,top=27mm,bottom=29mm,headheight=14pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{19,67,92}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={A rotation concordance over SO(4) with 218 prisms},
 pdfauthor={Nuutti Kuosa}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\HH}{\mathbb H}
\newcommand{\id}{\mathrm{id}}
\title{\vspace{-2em}\bfseries\LARGE A rotation concordance over $\SO(4)$\\[3pt]
with 218 prisms}
\author{\href{https://orcid.org/0009-0003-4770-6289}{Nuutti Kuosa}}
\date{\small 27 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct a smooth foliation transverse to the fibres of
$\SO(4)\times[0,1]\times\R^4$ whose end leaves are $y=c$ and $y=gc$.
A quaternionic factorization reduces the construction to two
three-dimensional parameter spaces. Moving the centre of one
rotation gives six time prisms. A deformation on the boundary of
a four-cube gives 212 more after antipodal identification. One
local evaluation follows a chain of at most three prism fillings.
We give explicit lower bounds for the vertical determinants in
the resulting charts. For any $C^2$ solution, prescribe four
leaf labels $a$ and choose independently for each the forward
transport from $y(0)=a$ or the backward transport from $y(1)=ga$.
At some common group element all four transports escape to
infinity. Their escape times may differ. A radial change of
variables realizes the corresponding integral growth threshold.
\end{abstract}

\section{The rotation problem}

Let $I=[0,1]$ and $G=\SO(4)$. On $G\times\R^4$ consider two
foliations by graphs. In the first the vector $y$ is constant.
In the second $g^{-1}y$ is constant. Can one pass between them
through a foliation of $G\times I\times\R^4$ that is everywhere
transverse to the fibres over $G\times I$? Hurder's question in
the list compiled by Langevin \cite[F.5.4]{List} asks for an
explicit $C^2$ construction. The framed
formulation in \cite[Problem~14.4]{Hurder} also specifies
transversality to the time slices. The fibre condition implies
that requirement.

An earlier solution in rank four uses immersion blocks and
interval certification \cite[Theorem~1.1]{K4}. Here we count
the cells directly and prove the determinant bounds analytically.
The obstruction to Ehresmann completeness in
\cite[Proposition~2.2]{K4} motivates a second question.
If we vary only time and keep $g$ fixed, which prescribed
transports must fail together? Section~\ref{escape} answers
this question for up to four transports.
For the small-rank loop splitting see \cite[Proposition~3.1]{Product}.

\begin{theorem}\label{main}
There is a smooth codimension-four foliation of $G\times I\times\R^4$
transverse to every fibre over $G\times I$. It is a product in time
near the two ends, with level maps
\[
                        y\qquad\text{and}\qquad g^{-1}y
\]
at times zero and one. The standard vertical vectors give a
normal framing. Under the counting convention below, the atlas
uses 218 time prisms over positive-dimensional parameter cells,
one per antipodal pair in the conjugation factor.
In the charts specified in Section~\ref{shorter},
\[
       |\det D_yK|\ \ge\ \frac{c_{218}}{4\cdot 16^4}
                                  (1+|y|^2)^{-3},
       \qquad c_{218}>0 .
\]
\end{theorem}

A prism is the product of a parameter cell with the time interval
used to extend its boundary atlas. We exclude time products at
vertices, the prescribed horizontal products on the exterior
of the left multiplication cube and its outer faces, global
coordinate changes and deformations preceding a filling. The
number of open charts depends on the cover. We claim no optimality.
The constant $c_{218}$ in Section~\ref{shorter} is approximately
$9.91\times10^{-10}$.

\paragraph{The two reductions.}
Identify $\R^4$ with the quaternions $\HH$. For a unit quaternion
$u$ put
\begin{equation}\label{actions}
              H_L(u)y=uy,\qquad H_C(u)y=uy\bar u .
\end{equation}
For $h=g^{-1}$ take $\alpha=h(1)$ and $\kappa=L_{\bar\alpha}h$.
Then $\kappa$ fixes $1$ and is conjugation by a unit quaternion,
unique up to sign. Thus it suffices to construct the concordances
for $H_L$ and $H_C$ over $S^3$, with the second invariant under
the antipode. Both preserve length by multiplicativity of the
quaternion norm and orientation by connectedness.

For each rotation we work in four fibre coordinates consisting of
a radius and three angles. Two angles range over many periods.
Local invertibility allows this freedom. It makes the displacement
of a parameter cell small in the derivatives that affect
transversality. We deform the full complex before filling the
prisms. Its last slice supplies the input on the next skeleton.
The resulting side atlases agree even when many prisms share a
lower face. Large derivatives inside one filled prism never
determine a further subdivision.

\begin{center}
\begin{tabular}{lrrr}
\hline
Construction & Left multiplication & Conjugation & Total\\
\hline
Uniform subdivisions, Section~\ref{symmetry}
   & $60\,608$ & $241\,856$ & $302\,464$\\
Moving centres, Section~\ref{shorter}
   & $6$ & $212$ & $218$\\
\hline
\end{tabular}
\end{center}

The uniform construction develops the gluing argument and gives
all the constants for a first example. Section~\ref{ends} explains
the passage to the whole fibre for either construction.
Section~\ref{shorter} proves the count and determinant estimate in
Theorem~\ref{main}. We adapt two steps of \emph{Fragmentation
at a spatial level} in \cite{Shin}. Staggered changes at parallel
walls leave one change constant on each small cell. Compression
towards that wall uses a cutoff protecting the other strips.
We give cubical estimates and arrange antipodal compatibility.

\paragraph{A restriction on every solution.}
The automatic normal framing has a further consequence. Wherever
a time transport is defined from end to end, its derivative gives
a homotopy of frames. We use this to bound the size of the set of
parameters for which the transport fails. Section~\ref{escape}
proves the simultaneous escape assertion in the abstract and
identifies the sharp growth threshold for the radial component
of the time lift.

\section{Charts on closed cells}\label{charts}

A transverse chart $K(s,x)$ is a smooth map to $\R^4$ with
invertible vertical derivative $D_xK$. On overlaps we require,
locally, $K'=T\circ K$ for a fixed smooth local diffeomorphism
$T$ of $\R^4$. Here fixed means independent of the parameters
$s$. The germ of $T$ at a chart value is determined on one
open fibre patch, so the transition identities follow on triple
overlaps. A family of such compatible charts covering the domain
is a transverse atlas. Equality of atlases means mutual
compatibility. An atlas is horizontal on a region if the
chart $x$ is admissible there. A chart depending only on $x$
gives a horizontal atlas wherever its derivative is invertible,
even if the chart is not globally injective.

Under any substitution of the total variables, the composed
charts have the original fixed transitions on open preimages.
It suffices to check their vertical derivatives. This observation
will apply also to base substitutions depending on the fibre.
A concordance is an atlas with an additional parameter in $I$
and product collars at both ends. Two concordances with equal
end atlases can be joined on consecutive time intervals by
affine rescaling. On a smaller open collar of the seam one uses
the common end charts.

We work on faces of a four-cube and on subdivisions of their
skeleta. Every free coordinate of an individual cell is
normalized to $[0,1]$. Charts on a closed cell times a closed
fibre box are given on open neighbourhoods, also in the fibre
direction. Conditions on closed strips are required on open
neighbourhoods of those strips. On a face, an atlas is
restricted by fixing the appropriate parameters. A normal
product of width $h$ along a face means that within distance
$h$ of it in the maximum norm the atlas is the pullback of its
restriction by setting the normal coordinates to their face
values. We impose this at every proper face. Simultaneous
projections to intersecting facets commute.

\begin{lemma}[Open gluing]\label{glue}
Suppose the atlases on the cells of a finite rectangular grid,
possibly times a time interval, restrict to each other on all
faces and have positive normal product widths. They glue by
open charts. The same rule works on each closed face of a cube
with its grid, compatibly over common subfaces.
\end{lemma}
\begin{proof}
Work first in the actual units of the grid. Choose $\omega>0$
smaller than all product widths and less than one quarter of
the shortest interval. On the open $\omega/2$-neighbourhood
of a closed face, set the fixed coordinates to their face
values and clamp the free coordinates to their closed
intervals. Pull back the atlas of that face. At the endpoint
of a clamped interval use the chart from the lower face,
which is independent of the clamped coordinate in an open
collar. Thus the pullback has smooth charts across the clamp.

Two faces with intersecting neighbourhoods meet. Indeed their
coordinate intervals or endpoints could otherwise be separated
by at least one grid interval in some coordinate. On an
overlap the point lies within $\omega/2$ of the common face.
The extra projections in either chart lie in product collars,
so both prescriptions give the same atlas from that face.
They agree with the interior atlases by the same reasoning.
This proves the assertion, including at multiple intersections.
The argument applies in the coordinates of each incident
original facet. It uses no smooth structure on the embedded
corners of the boundary of the four-cube.
\end{proof}

The width used to choose a crossing chart need not decrease
the normal product width on a closed cell. The latter is an
equality of atlases on that cell, and all crossing charts are
compatible with this equality.

\section{The initial family and its fibre coordinates}\label{initial}

We use the functions
\[
 \gamma(t)=
 \begin{cases}
 e^{-1/t}& t>0,\\
 0&t\le0,
 \end{cases}
 \qquad
 \beta(t)=\frac{\gamma(t)}{\gamma(t)+\gamma(1-t)},\qquad
 \sigma(t)=\beta(3t-1).
\]
They are smooth and $\beta$ increases from zero to one on
$[0,1]$, with constant extensions. We will use $\beta'\le2$.
For $0<t<1$ set $\nu=t(1-t)$ and $d=(1-2t)/(2\nu)$.
Then $\beta=(1-\tanh d)/2$ and
\[
 \beta'(t)=\frac{1-2\nu}{4\nu^2\cosh^2 d}\le2 ,
\]
since $\cosh^2d\ge1+d^2$ and
$8\nu^2(1+d^2)-(1-2\nu)=(1-2\nu)(1-4\nu)\ge0$.

Write $\mathcal Q=\partial[-1,1]^4$. For $c>0$ let $F_c$
apply the following odd function to each component,
\[
               v\longmapsto 2\beta((v+c)/(2c))-1 .
\]
Put $\mathcal D(w)=F_{3/4}(w)/|F_{3/4}(w)|$ for
$w\in\mathcal Q$. The denominator is at least one.
In normalized free coordinates $s_i$ we have $w_i=2s_i-1$.
Each component saturates at distance $1/8$ from its respective
endpoint in these units. The map is a normal product of width
$1/16$ along every subface, and
$\|D_s\mathcal D\|\le16/3$ by the step estimate and orthogonal
projection in the derivative of normalization.

Use $\HH=\C^2$ in the basis $1,\mathbf i,\mathbf j,\mathbf k$.
Take the following box and map on a neighbourhood of it,
\begin{align}
 B&=[1,2]\times[-2048,2048]\times[-16384,16384]
                         \times[\pi/6,\pi/3],\label{box}\\
 x&=(r,a,b,v),\qquad
 E(x)=r(\cos v\,e^{\mathbf i a},\sin v\,e^{\mathbf i b}).
 \label{angles}
\end{align}
The columns of $DE$ are orthogonal with lengths
$1,r\cos v,r\sin v,r$. Thus $E$ is a local diffeomorphism.
The two long angle intervals are possible because all chart
comparisons are local. At the end we use just one inverse
branch of $E$.

For either choice $H$ in \eqref{actions} take as initial chart
\begin{equation}\label{initialchart}
     K(w,x)=U(w)E(x),\qquad U(w)=H(\mathcal D(w)).
\end{equation}
For any chart on a cell use Euclidean operator norms and put
\[
          P=(D_xK)^{-1}D_sK,\qquad P_i=e_i^{\mathsf T}P .
\]
These are independent of fixed chart changes. A unit tangent
variation of $u$ in \eqref{actions} changes the action matrix
at rate at most two, by the product rule and quaternion norms.
For \eqref{initialchart}, in a unit direction $h$ in the cell,
\[
          Ph=(DE)^{-1}U^{\mathsf T}(D_hU)E,\qquad
          \|D_hU\|\le32/3 .
\]
The middle matrix $U^{\mathsf T}D_hU$ is skew-symmetric, so its
value on $E$ is perpendicular to the radial column of $DE$.
The lengths of the angular columns are at least $r/2$. Hence
\begin{equation}\label{rows0}
                P_r=0,\qquad \|P_a\|,\|P_b\|\le64/3 .
\end{equation}
These bounds do not depend on the lengths of the angular
intervals.

\section{Three graph deformations}\label{deformations}

Start with $X_3=\mathcal Q$. In dimension $p$ subdivide every
axis of every cell of $X_p$ into $M_p$ equal intervals, using
the same subdivision on common faces. Denote the subdivided
complex by $Y_p$. For $p\ge1$ put
\[
                X_{p-1}=Y_p^{(p-1)},
\]
the entire $(p-1)$-skeleton. All these complexes are pure in
their indicated dimensions. Coordinates on shared faces are
given the same direction. In the first subdivision they increase
in the original axes. We specify the remaining directions for
the conjugation action in Section~\ref{symmetry}.

In decreasing order of $p$ choose the axis $z$ and the number
of intervals as follows.
\[
\begin{array}{c|c|r|cc}
 p&z&\text{length }\ell\text{ of the fibre interval}
       &M_p\text{ for }H_L&M_p\text{ for }H_C\\ \hline
 3&r&1&4&8\\
 2&a&4096&3&3\\
 1&b&32768&2&2
\end{array}
\]
Here $p$ denotes the dimension of the largest cells at this
stage. The same choice is made on all of $X_p$, including
its lower faces.

\subsection{The map of a cell}

Put $M=M_p$, $N=p+1$, and let $[l,l+\ell]$ be the interval of
the active coordinate $z$. The fibre levels used as walls are
\begin{equation}\label{levels}
   \Delta=\frac{\ell}{N+1},\qquad y_j=l+(j+1)\Delta,\qquad
   0\le j<N,\qquad \omega_z=\Delta/8 .
\end{equation}
We use $\omega_z$ as a closed half-width about each wall.
Define the following functions on a normalized cell axis,
\begin{equation}\label{steps}
 \begin{aligned}
   g_j(s)&=\beta\big(2(Ms-j)-1/2\big),\\
   f_j(s)&=
   \begin{cases}
     g_j(s)& M=N,\\
     \big(g_j(s)+1-g_j(1-s)\big)/2& M=2N .
   \end{cases}
 \end{aligned}
\end{equation}
Each $f_j$ fixes the two endpoints. In an interval of index
$m$, numbered from zero, at most one $f_j$ varies. Its index
is $m$ for $M=N$ and $\min(m,M-1-m)$ for $M=2N$. The change
is confined to the middle half of the interval. In the second
case $f_j(1-s)=1-f_j(s)$.

On $|z-y_j|\le\Delta/4$ put $W_i(s,z)=f_j(s_i)$ for every
free coordinate of the cell. Interpolate between adjacent
vectors on the gaps of length $\Delta/2$, using the step
$\beta$ rescaled to the gap. Outside the extreme bands use
the respective extreme formula. Thus $W$ is smooth. On each
cell deform the base argument by
\begin{equation}\label{graph}
     F_t(s,z)=(1-t)s+tW(s,z),\qquad 0\le t\le1 .
\end{equation}
In a concordance use $t=\sigma(\tau)$ on its own unit
interval. Keep all fibre coordinates unchanged. The maps
agree on faces because the endpoints are fixed. An input
normal product of width $1/16$ remains a product within
distance strictly less than $\min(1/16,1/(4M))$ of an old
face. Indeed each affected $W_i$ is then the corresponding
endpoint, the changed argument stays in the input collar,
and the other components are independent of $s_i$.

At $t=1$ the result is a normal product on the new cells of
$Y_p$ of width $1/16$ in their own normalized coordinates.
All the $f_j$ are constant in a neighbourhood of each
division point of half-width $1/(8M)$, including when used
in an interpolation. The input on $X_{p-1}$ will be the
restriction of this last atlas.

\subsection{Vertical derivatives}

Write $\xi=t\partial_z W$. Since the entries of adjacent
vectors differ by at most one, the step estimate gives
$|\xi|\le 4\sqrt p/\Delta$. For a chart $K$ on the current
cell, evaluate $P$ at $(F_t(s,z),x)$. The new vertical
derivative is
\[
        D_xK\big(I+P\xi e_z^{\mathsf T}\big).
\]
The second factor has determinant $1+P_z\xi$. For a common
row bound $R_z\ge\|P_z\|$ and $N$ wall levels put
\[
                 \mu=\frac{4\sqrt p\,(N+1)R_z}{\ell}.
\]
Here $N=p+1$. The same estimate applies to any $N$ when
successive coordinate values belong to $[0,1]$ and the
transition profile and spacing are as in \eqref{levels}.
If $\mu<1$ the determinant is at least $1-\mu$ throughout.
In the final slice write $s'$ for normalized coordinates of
a new cell, including the case of a face. On this slice the
new rows are
\begin{equation}\label{rows}
 P'_i=\left(P_i-\frac{P_i\xi}{1+P_z\xi}P_z\right)D_{s'}W,
 \qquad
 \|P'_i\|\le\frac{4\|P_i\|}{1-\mu}.
\end{equation}
The identity follows by multiplying by the inverse of the
rank-one perturbation. For the estimate, each derivative of
an $f_j$ is at most $4M$ in the old units and the new interval
has length $1/M$. The spatial derivative is diagonal before
restriction and interpolation preserves the bound. Restricting
to a face merely deletes columns.

Starting with \eqref{rows0} we obtain the following sufficient
values for both actions.
\begin{equation}\label{rowtable}
\begin{array}{c|c|c|c}
 p&z&R_z&\mu\\ \hline
 3&r&0&0\\
 2&a&256/3&\sqrt2/3\\
 1&b&2048/3&1/4
\end{array}
\end{equation}
Indeed the first step multiplies each angular bound by at
most four. The second multiplies the remaining one by at most
eight since $\sqrt2/3<1/2$. Only the derivatives in the last
slice occur in the next application of \eqref{rows}. In
particular the time derivative of \eqref{graph} is absent.

\subsection{Which walls must remain horizontal?}

A wall in a cell $e$ is specified by a triple $(i,c,\omega)$.
The requirement is horizontality on $e$ throughout the strip
$|x_i-c|\le\omega$. We give each cell $e$ of $X_p$ a list
$A(e)$ of walls, using only earlier fibre axes. These lists
are empty on $X_3$. They satisfy
\[
            A(e')\supset A(e)\qquad(e'\text{ a face of }e).
\]
During \eqref{graph} every old wall on $e$ stays horizontal.
The base image remains in $e$, and the identity fibre chart
pulls back to itself even with the new time parameter.

For a cell $D$ of $Y_p$, let $e(D)$ be its smallest containing
cell in $X_p$. Let $J(D)$ consist of those $j$ for which $f_j$
is constant on every free subdivision interval of $D$ in the
coordinates of $e(D)$. A fixed coordinate eliminates no index.
By \eqref{steps},
\begin{equation}\label{nested}
 |J(D)|\ge p+1-\dim D,\qquad
 J(D')\supset J(D)\quad(D'\text{ a face of }D).
\end{equation}
For $j\in J(D)$ and $|z-y_j|\le\omega_z$ the map $W$ is
constant in the base directions of $D$. This remains true
on a relative open neighbourhood, since every jump is
separated from the interval ends. The last slice chart
therefore depends only on the fibre there and is horizontally
equivalent to $x$ by the vertical derivative test.

For every new cell define
\begin{equation}\label{newlist}
  A'(D)=A(e(D))\ \cup\
            \{(z,y_j,\omega_z)\mid j\in J(D)\}.
\end{equation}
These walls are horizontal on the last slice. A face $D'$
has $e(D')$ a face of $e(D)$, possibly the same cell. The
coordinate directions on common faces agree, so the inclusion
in \eqref{nested} holds also at old faces. Thus $A'(D')$
contains $A'(D)$. On $X_{p-1}$ we take $A'$ as the input
lists. This completes the specifications in decreasing
dimension.

\section{Filling the prisms}\label{prisms}

Put
\[
     \rho_p=4^{-p},\qquad h_0=1/16,\qquad
     h_p=\frac{h_{p-1}}{16M_p}\quad(1\le p\le3).
\]
Widths $h_p$ are measured in unit cell and time coordinates.
All wall widths are in the original fibre units of \eqref{box}.

\begin{proposition}\label{fill}
For each $X_p$ with the input just constructed there is a
concordance to the horizontal atlas. Throughout the concordance
on a cell $e$, every wall $(i,c,\omega)\in A(e)$ is horizontal
with half-width $\rho_p\omega$. The concordance is a normal
product at every original face of $X_p$ and on its time collars
with widths at least $h_p$.
\end{proposition}
\begin{proof}
In dimension zero each input atlas is horizontal on its
vertex. Use the horizontal time product. Suppose $p\ge1$
and the result has been obtained on $X_{p-1}$. On the first
half of the time interval of $X_p$ perform \eqref{graph} with
$t=\sigma(2\tau)$ for time $\tau$. For the second half use
the prism time $2\tau-1$.

Consider a $p$-cell $D$ of $Y_p$. On the bottom of its prism
use the last slice of \eqref{graph}, on the top the horizontal
atlas, and on the sides the concordance already obtained on
the whole skeleton $X_{p-1}$. All these restrictions agree at
the intersections. They are normal products along their
subfaces with widths at least $h_{p-1}$, since the bottom
allows $1/16$ and the side concordance has time collars as well.

Choose $j=\min J(D)$, which exists by \eqref{nested}. The whole
boundary of the prism is horizontal at $z=y_j$ with half-width
$\rho_{p-1}\omega_z$. Indeed each side has this wall in its
own input list. The same holds for all old walls of $A(e(D))$
with their half-widths multiplied by $\rho_{p-1}$. This
simultaneous conclusion on the prism boundary is the reason
for using the whole skeleton in the preceding step.

\paragraph{A map of a boundary band.}
In coordinates $s\in[0,1]^{p+1}$ of the prism set
$\delta=h_{p-1}/4$. Define
\[
 q(t)=t\beta((t-\delta)/\delta)\quad (0\le t\le1/2),\qquad
 q(t)=1-q(1-t)\quad(1/2\le t\le1).
\]
This function equals the identity near $1/2$ and is constant
at both ends. Put $Q(s)=(q(s_i))_i$ and
$d(s)=\min_i\{s_i,1-s_i\}$. On the open band $d(s)<\delta$
the point $Q(s)$ lies on the boundary. More precisely, for
any coordinate at distance less than $\delta$ from an endpoint,
the map on this patch takes values in the corresponding fixed
facet. On overlapping patches it maps into the intersection,
where the prescribed atlases agree. This gives smooth local
pullbacks. No differentiation of $d$ is needed.

On the boundary itself this change preserves the prescribed
atlas. It changes only coordinates within $2\delta$ of an
endpoint and keeps them within the same product collar.
The original and changed arguments there have the same
projection onto the lower face. This reasoning applies to
all changed coordinates at once. For inward time use
\begin{equation}\label{prismtime}
 T(s)=\prod_i
       \beta(4s_i/\delta-2)\,\beta(4(1-s_i)/\delta-2).
\end{equation}
This is zero for $d(s)\le\delta/2$ and one for
$d(s)\ge3\delta/4$.

\paragraph{Compression into the chosen wall.}
We adapt the triangular compression in the proof of the lemma
in \emph{A slab with one free end} in \cite{Shin}. Here the
cutoff protects all the inherited walls at once. Set
\[
 \psi(x)=\prod_{(i,c,\omega)\in A(e(D))}
        \beta\left(\frac{6|x_i-c|}{\rho_{p-1}\omega}-2\right).
\]
The empty product is one. The absolute value causes no loss
of smoothness, since the factor is constant near $x_i=c$.
No factor uses $z$. Let $A_t$ change only $z$, by
\begin{equation}\label{compress}
 z\longmapsto z+t\psi(x)(1-\eta_p)(y_j-z),
 \qquad
 \eta_p=\frac{\rho_{p-1}\omega_z}{4\ell}.
\end{equation}
This maps the box into itself by convexity. Its determinant is
$1-t\psi(1-\eta_p)\ge\eta_p>0$, since the only changed row
has this diagonal entry.

Pull back the boundary charts on the band by
\[
                    (s,x)\longmapsto (Q(s),A_{T(s)}(x)).
\]
Near a facet, for normal distance at most $\delta/4$, this is
the required product. Indeed $T=0$, the normal component of
$Q$ is fixed, and the changes in the other components preserve
the facet atlas as proved above.

On the open overlap $3\delta/4<d(s)<\delta$ the substitution
in the fibre is the fixed map $A_1$. If $\psi=1$, the new
distance to $y_j$ is at most
$\eta_p\ell=\rho_{p-1}\omega_z/4$. If $\psi<1$, an old
coordinate lies within $\rho_{p-1}\omega/2$ of its wall and
has not changed. In both cases the image is in an open
horizontal region of the boundary atlas. Its pullback is
horizontal since $A_1$ is a fixed local diffeomorphism. Use
the horizontal chart on the open core $d(s)>3\delta/4$.
This proves open gluing across the inner edge of the band.

On an old strip $|x_i-c|\le\rho_{p-1}\omega/3$ we have
$\psi=0$. Thus the fibre is unchanged there even with varying
$T$. The required closed half-width
$\rho_p\omega=\rho_{p-1}\omega/4$ lies strictly inside this
strip. This proves preservation of the old walls. It also
covers intersections of any number of them.

\paragraph{Widths and gluing.}
All these prisms have the same given atlas on any shared side,
with normal products on open collars. Apply Lemma~\ref{glue}
in every old cell. On an old subface the restrictions are
exactly the concordance on its subdivided cells. Near the
subface the projection sets the same normal coordinates on
every incident cell. Hence we have a normal product of width
at least $\delta/(4M_p)$ in old units, also across the internal
seams of the subface. The prism time collars have width at
least $\delta/8$ after returning to the full time interval.
These bounds are both at least $h_p$. The deformation on the
first half has longer collars by \eqref{graph} and the end
plateaus of $\sigma$. Its last slice agrees with the bottoms
of all prisms, so the time seam is an open product seam.
Indeed, for $1/3<\tau\le1/2$ we pull this slice back by time
projection. The bottom collars do the same from the other side.
Thus no grid hypothesis on the first half is needed. We use
conservative widths throughout.

The substitutions were made on open preimages of charts
over closed cells and the full closed fibre box. In
\eqref{graph} the vertical determinant has a strict positive
factor and \eqref{compress} has one as well. These conditions
persist on neighbourhoods of the closed fibre faces, and all
uses of a wall at a gluing have strict margins. Around each
point of the compact parameter and fibre boxes take an open
extension with these properties. In a finite subcover a common
positive margin is available by shrinking the patches first.
The branch used in Section~\ref{ends} stays strictly inside the
box by the radial and angular bounds there. This proves the proposition.
\end{proof}

\section{Symmetry and the number of prisms}\label{symmetry}

For $H_L$ retain increasing directions on all axes. For $H_C$
we require invariance under the antipode $w\mapsto-w$ on
$\mathcal Q$ with the fibre unchanged. The starting chart
\eqref{initialchart} is invariant since $\mathcal D$ is odd and
$H_C$ is even. For the first subdivision an opposite cell has
the normalized coordinates $1-s_i$. The symmetry in
\eqref{steps} for $M=8$ gives the same relation for the images
under $W$ and $F_t$. The wall indices and hence the lists on
opposite cells agree.

The first subdivision has a division point at the centre of
each original axis. Orient every subsequent free interval
away from that centre, using the original coordinate in
$[-1,1]$. Each such interval is contained in one closed
half-axis. Two cells with a common free interval use the same
orientation there, and opposite cells now have identical
normalized coordinates. Thus the remaining graph substitutions
and lists correspond under the antipode. In the prism
construction $q(1-s)=1-q(s)$, and $T$ in \eqref{prismtime}
is invariant under any coordinate reflection. Opposite prisms
use the same smallest wall index and the same cutoff in
\eqref{compress}. Starting at the vertices and returning up
the skeleta proves antipodal invariance of the whole
concordance as an atlas.

For the count let $m$ be the first subdivision number, either
four or eight. The number of $k$-cells of $Y_3$ is
\[
        n_k=\binom4k m^k\big((m+1)^{4-k}-(m-1)^{4-k}\big).
\]
Indeed, after choosing the varying coordinates and their
intervals, at least one of the fixed coordinates must be an
endpoint of the original cube. Subdividing the $2$-skeleton
with three intervals per axis gives
\[
                  m_2=9n_2,\qquad m_1=3n_1+12n_2
\]
squares and edges, respectively. Each old edge contributes
three edges and each square has twelve new interior edges.
The last subdivision gives $2m_1$ edges. Thus before symmetry
the number of prisms filled by \eqref{compress} is
$n_3+m_2+2m_1$.
\[
\begin{array}{c|r r r|r r|r}
        & n_3 & n_2 & n_1 & m_2 & 2m_1 & \text{prisms used}\\ \hline
 H_L &512&1\,536&1\,568&13\,824&46\,272&60\,608\\
 H_C &4\,096&12\,288&12\,352&110\,592&369\,024&241\,856
\end{array}
\]
In the last column for $H_C$ take one representative per
antipodal pair. No closed cell is its own opposite since it
lies in an original facet. The total for this uniform construction is $302\,464$.
We count one time prism per retained positive-dimensional cell.

The formulas also permit pointwise use. In the first half of
a stage evaluate \eqref{graph} in the cell containing the
parameter. In the second half choose the incident prism and
test for the core or a facet patch of the band. The core
uses the identity chart. On a facet patch evaluate
\eqref{compress} and pass to the indicated bottom, top or
side. A side uses the next skeleton, a bottom the last
slice of the current deformation, and a top the identity.
At intersections one may use the common face charts of
Lemma~\ref{glue}. Thus a local evaluation follows a single
chain of restrictions and substitutions, with at most one
compression and one graph deformation at each level. The
finite lists needed along the chain follow from
\eqref{steps} and \eqref{newlist}.

In using \eqref{newlist} on a side one must find its own
smallest containing old cell. For example, an edge of $Y_2$
can lie on an old edge of $Y_3$ shared by several squares.
In this case its list of radial walls is computed using only
the varying axis of the old edge. An edge in the interior
of an old square inherits the radial list computed using
both axes of the square. Carrying the list of an arbitrarily
chosen incident square in the first case could give different
cutoffs on the common edge.

\section{The sphere, the end maps and the full fibre}\label{ends}

\subsection{Returning to the given rotations}

For either action reverse the concordance of
Proposition~\ref{fill} on $\mathcal Q$. It now starts at the
horizontal atlas. Pull back to the unit sphere by
$w=F_{1/3}(u)$. Every point of $S^3$ has a coordinate of
modulus at least $1/2$. Consequently a neighbourhood maps
into one fixed facet and the pullback is smooth there. If
two such choices are possible on an overlap, the image lies
in the intersection of the facets and the restricted atlases
agree. For $H_C$ the resulting atlas descends to
$\R P^3$ by using local smooth lifts of the double cover and
the invariance just proved.

Put $V(u)=\mathcal D(F_{1/3}(u))$. This map is odd and
$\langle V(u),u\rangle>0$, since each nonzero component of
$u$ retains its sign. For the next time interval use the
single chart
\begin{equation}\label{correct}
 H\left(
 \frac{(1-\sigma(t))V(u)+\sigma(t)u}
 {|(1-\sigma(t))V(u)+\sigma(t)u|}
 \right) E(x) .
\end{equation}
It starts at the required chart \eqref{initialchart} after
the pullback and ends at $H(u)E(x)$. The entire expression
is even in $u$ for the conjugation action.

To pass from the periodic coordinates to the open unit ball,
fix
\[
        c=E(3/2,0,0,\pi/4),\qquad \varepsilon=1/16 .
\]
In both preceding intervals make the fixed substitution
\begin{equation}\label{branch}
            x=E_{\mathrm{loc}}^{-1}(c+\varepsilon y),
                  \qquad |y|<1 .
\end{equation}
Here is the branch explicitly. For
$(z_1,z_2)=c+\varepsilon y$ take the length as $r$, the two
right-half-plane arguments as $a,b$, and
$v=\arctan(|z_2|/|z_1|)$. Each component of $c$ is
$3/(2\sqrt2)>1$, so both real parts are positive and the
ratio of moduli is between $15/17$ and $17/15$, strictly
between $\tan(\pi/6)$ and $\tan(\pi/3)$. Also
$23/16<r<25/16$. The branch is smooth and lands in the
interior of \eqref{box}. This same branch works for every
parameter value.

The first time collar is horizontal in $y$, since
\eqref{branch} is a fixed local diffeomorphism. The second
interval ends at $H(u)(c+\varepsilon y)$. For the third
interval take
\begin{equation}\label{translate}
                   H(u)\big((1-\sigma(t))c+\varepsilon y\big).
\end{equation}
Its vertical derivative is $\varepsilon H(u)$. At the end,
fixed postcomposition by multiplication by $1/\varepsilon$
gives precisely $H(u)y$. Use the three intervals on equal
thirds of $I$, with $t$ in \eqref{correct} and
\eqref{translate} the rescaled time of the respective third.
Their product collars agree as atlases. At both ends we may
use the exact charts $y$ and $H(u)y$ on open collars.

\subsection{Combining the two factors}

Unit quaternion conjugation on the imaginary quaternions
gives the diffeomorphism $\R P^3\cong\SO(3)$. Indeed the kernel
on $S^3$ is the pair of real unit quaternions. Conjugation
by $\cos(\theta/2)+v\sin(\theta/2)$ rotates by $\theta$ about
the imaginary unit $v$, giving surjectivity. The differential
at $1$ sends $v$ to the skew map $x\mapsto 2v\times x$ on
imaginary vectors. This is an isomorphism, and translations
give the local diffeomorphism property everywhere. We may
therefore parameterize the second concordance by rotations
$\kappa$ fixing $1$. Denote the two sets of local charts on
the ball by $K_L(u,t,y)$ and $K_C(\kappa,t,y)$.

\begin{proof}[Assembly for Theorem~\ref{main}]
For $g\in G$ set
\[
       h=g^{-1},\qquad \alpha=h(1),\qquad
       \kappa=L_{\bar\alpha}h,\qquad L_{\alpha}y=\alpha y .
\]
Then $\kappa(1)=1$ and $h=L_\alpha\kappa$. On $|y|<1$ use
the following charts on open preimages of their domains,
\[
 \begin{cases}
  K_C(\kappa,2t,y)&0\le t\le1/2,\\
  K_L(\alpha,2t-1,\kappa y)&1/2\le t\le1 .
 \end{cases}
\]
The ball is invariant under $\kappa$. The two time collars
at the middle admit the common chart $\kappa y$ over the
whole group. The first and last collars admit $y$ and
$\alpha(\kappa y)=g^{-1}y$. All these substitutions preserve
the vertical derivative condition.

Finally insert $R(y)=y/\sqrt{1+|y|^2}$ into these charts.
It is a rotation-equivariant diffeomorphism from $\R^4$ to
the open ball, with determinant $(1+|y|^2)^{-3}$. On the
end collars postcompose by the fixed map $R^{-1}$ to
recover the prescribed level maps on the full product.
All charts are submersions. Their local level sets, with
connected components taken in small product neighbourhoods,
define plaques by the fixed transition rule. Since $G$ is
connected, on each end slice each fibre of the stated level
map is connected. The leaves of the restricted foliation
are therefore exactly the required graphs.

The vertical tangent space complements the common plaque
tangent space. Its four standard vectors project to a frame
of the normal bundle. Since the vertical space lies in
every time slice, the foliation is transverse to these
slices as well. This argument applies unchanged to the smaller
subdivision in Section~\ref{shorter}.
\end{proof}

\subsection{A determinant check for local evaluation}

Here we specify the choice of chart for this estimate.
Use \eqref{initialchart} on the input, the identity on the
horizontal cores, top faces and vertices, and the indicated
compositions on the other patches. On a seam use a chart
from the common face. For arbitrary fixed postcompositions
the determinant would depend on the choice of target
coordinates.

For these choices $|\det DE|=r^3\cos v\sin v\ge\sqrt3/4$
on $B$. Each of the three graph substitutions occurs at
most once in a branch and has determinant factor at least
$1-\mu$ by \eqref{rowtable}. The product of these lower
bounds exceeds $3/8$. The compressions occur at most once
per level and have respective lower bounds
\[
   \eta_3=1/2560,\qquad \eta_2=1/512,\qquad \eta_1=1/96
\]
by \eqref{levels} and \eqref{compress}. At a base projection
the fibre map is the identity. More explicitly, on the band
of a prism a chart is a chart of one of its facets composed
with one compression. A bottom uses the current graph map
and ends the descent, a top is horizontal, and a side
descends one level. The input of a lower graph map contains
only the earlier graph maps, once each, and no earlier
compression. This proves the stated multiplicity bounds even
when restrictions are needed at several faces.

Thus a uniform lower bound for the absolute determinant on
the box in these charts is
\[
                c_*=\frac{\sqrt3}{4}\,
                   \frac{3}{8\cdot2560\cdot512\cdot96}.
\]
Since $|\det DE|\le4$, the inverse branch in \eqref{branch}
contributes at least $\varepsilon^4/4$. The translation
stage contributes $\varepsilon^4$ on its own. The rotations
in the combination have determinant one. Consequently on the
full fibre the indicated charts have absolute vertical
determinant at least
\[
                  \frac{\varepsilon^4 c_*}{4}
                         (1+|y|^2)^{-3}.
\]
This also holds for the exact end and middle charts on their
collars. The estimate concerns exact derivatives. It gives
no bound on relative error in a floating point determinant
calculation.

\section{A construction with 218 prisms}\label{shorter}

This section gives a separate bound. Retain the two actions, the
saturated cube boundary $\mathcal Q$, the step $\beta$, the local
diffeomorphism $E$ and the prism filling of the preceding construction.
For both angle intervals use $[-2^{19},2^{19}]$, of length
$\ell_*=2^{20}$. All other fibre intervals are unchanged.
We use six prisms for left multiplication and 212 for conjugation,
counted as in Section~\ref{symmetry}. The reduction comes from moving
the entire rotation with the radius. The first deformation thus need
not preserve faces of a domain grid. Each subsequent deformation will
preserve the inherited walls.

\subsection{The common filling rule}

Use $\rho_p=4^{-p}$ as before. In a $p$-dimensional base cell, with
$p=3,2,1$ in descending order, the current fibre coordinate is
$r,a,b$, respectively. A wall is a closed strip about a constant
value of that coordinate. The following features of the prism proof
are useful here.

\begin{lemma}[Replacement of a stage]\label{replace}
Let $X_p$ be a finite complex of closed coordinate boxes as in
Section~\ref{prisms}. At each level subdivide compatibly into
rectangular cells. Use the resulting inner skeleton for the next
level, with prescribed horizontal products on any remaining
boundary. At each level use $0<\delta\le 1/64$ with $3\delta$
smaller than every available boundary product width in the new
unit coordinates, including the side collars returned by the
lower levels. Suppose the following rules hold at every level.
\begin{enumerate}
\item A deformation can replace the first half of a stage whenever
it has invertible vertical derivatives, is compatible on the cells,
has product collars at the old faces, and preserves each required
old horizontal strip throughout. Its last slice must be a normal
product at \emph{every face of the new grid}, of width greater
than $3\delta$ in the new unit coordinates. Use the same time
plateaus as before. If the input itself satisfies the last-slice
conditions, the deformation may be omitted and the prism may
use the entire time interval. A prescribed horizontal exterior
with a product overlap may be left outside the grid.
\item In the resulting grid give each top-dimensional cell at least
one wall on which the entire cell is horizontal as an atlas. Its
sides inherit this wall. At intersections keep \emph{all} required
walls, including those from each incident cell. An old wall required
on a cell must be required on its faces, possibly with additional
ones there. The bottom and the tops of the prisms are the last slice
and the horizontal atlas, respectively.
\item Require that the new wall coordinate differ from every
protected coordinate. On a prism use the boundary pullback and the cutoff of
\eqref{compress}. If a chosen wall has half-width $\omega$ in an
interval of length $\ell$, take $\eta=\rho_{p-1}\omega/(4\ell)$.
The cutoff protects the old strips, which all use other coordinates.
When a side lies on an outer boundary prescribed horizontal, use the
horizontal product on that side. At a vertex any one chart with
invertible vertical derivative represents the horizontal atlas.
\end{enumerate}
Then there is a concordance to the horizontal atlas. Each
incoming wall of half-width $\omega'$ on a cell stays horizontal
there with half-width $\rho_p\omega'$. Each filled prism has
normal products of width $\delta/4$ in its own unit coordinates
at every facet, including the time ends. In the original cell
and time coordinates the widths are rescaled by the corresponding
side lengths. Each evaluation branch uses at most one compression
per level, with vertical determinant at least
$\rho_{p-1}\omega/(4\ell)$ at level $p$ when used.
\end{lemma}
\begin{proof}
Induct on $p$, starting with the horizontal time product at a
vertex. The induction assertion is that all incoming walls of
half-width $\omega'$ survive with half-width $\rho_p\omega'$,
including on the time collars. Use the output on the entire
inner skeleton as the side data. On each side the induction
assertion preserves the chosen wall with half-width
$\rho_{p-1}\omega$ and every incoming wall with half-width
$\rho_{p-1}\omega'$. This also holds on prescribed horizontal
sides. The top and bottom have the same properties. Hence the
overlap and old-strip arguments of \eqref{compress} apply
unchanged, retaining the fraction $\rho_p/\rho_{p-1}=1/4$
for the incoming walls. No time rescaling is needed at an
omitted deformation. A horizontal exterior extends across the
outer faces by the resulting normal products, even at their
intersections. Choose common positive collar
widths inductively, taking $\delta$ less than one third of the least
input width in the new prism coordinates and at most $1/64$. At the
end of the first half, when a grid is introduced, use time projection
for the seam. This uses only the last slice on a time interval. No
smoothness of a nearest-face selector is needed.
\end{proof}

One common choice in this section is
$\delta_p=2^{-7-5(p-1)}$. Initially there are widths of at least
$1/16$ in unit coordinates. A filled prism retains $\delta_p/4$.
On a split spatial axis the returned width is at least
$(\delta_p/4)/2$, and on an unsplit axis at least $\delta_p/4$.
Independently the time width is at least $(\delta_p/4)/2$ on
a half interval and $\delta_p/4$ on a full interval.
At level one we have $3\delta_1=3/128<1/16$.
At levels $p=2,3$ the sides come from level $p-1$ and
$3\delta_p<\delta_{p-1}/8$. On an old face in a deformation the endpoint
plateaus preserve the original width or at least $1/16$.
The three filling widths and conservative returned widths, including
the possible rescaling on an axis, are
\[
\begin{array}{c|ccc}
 p&1&2&3\\ \hline
 \delta_p&2^{-7}&2^{-12}&2^{-17}\\
 \delta_p/8&2^{-10}&2^{-15}&2^{-20}
\end{array}
\]
The estimates are on the closed box. Graphs change only base
arguments, and compressions map the box into itself. On the
open extensions of these local charts we need only strict
invertibility, which persists by continuity.

\subsection{Left multiplication on one parameter cube}\label{tinyL}

For $x\in\operatorname{Im}\HH$ use the unit quaternion
\[
  u(x)=\frac{1-|x|^2+2x}{1+|x|^2},\qquad u(\infty)=-1.
\]
Write $\Pi(x)$ for the unit quaternion with imaginary direction $x/|x|$
and angle $\pi\beta(16|x|-1/2)$, with $\Pi(0)=1$. This gives
$\Pi(x)=-1$ for $|x|\ge3/32$. Interpolate the angle $2\arctan|x|$ of
$u$ to the angle of $\Pi$. This is smooth even at zero and infinity.
At zero the angle is a scalar multiple of $2\arctan|x|$ nearby,
and at infinity its difference from $\pi$ is a scalar multiple
of $2\arctan(1/|x|)$ nearby. The cosine is even and the sine divided
by the radial variable extends smoothly in each chart.

Put $\theta(s)=\operatorname{sgn}(s)\beta(2|s|-1/2)$, with
$\theta(0)=0$, and apply $\theta$ separately to the three components.
In $\Pi$ deform the input from $x$ to $\theta(x)$ by linear
interpolation. At $|x_i|\ge3/4$ this stays outside the support of
the change from $-1$. In each of these first two deformations
write $q_t(x)$ for the interpolated unit quaternion. The chart
is $q_t(x)E(r,a,b,v)$. Left multiplication is a rotation
independent of the fibre variables, so its vertical determinant
factor is one, also on the exterior where $q_t=-1$ in the
second deformation.

Now put $z=(r,a,b)$, with left endpoints $l_i$ and lengths
$\ell_i$, and set
\[
 d_i(z_i)=\beta\big(4(z_i-l_i)/\ell_i-3/2\big)-1/2,\qquad
 K_t(x,r,a,b,v)=\Pi\big(\theta(x)-t d(z)\big)E(r,a,b,v).
\]
Here and below the deformation parameter $t$ can be given plateaus.
For $|x_i|\ge3/4$ the displayed chart is $-E$ for every $t$.
For $|x_i|\le1/4$ it is independent of $x_i$.

The vertical derivative of $K_t$ is invertible. Radial and
tangential variations of the unit quaternion are orthogonal. Thus
$\|D\Pi\|\le32\pi$ by the radial derivative and
$|\sin(\pi\beta(16|x|-1/2))|/|x|\le32$ on the angular variation.
Because $|K_t|=r$, its derivative in the unit radial output direction
has row $(1,0,0,0)$. On the other three columns, multiply on the
left by the inverse of the unperturbed angular derivative
with the rotation held fixed. This costs at most $2/r$ in
orthonormal frames. The errors in the $a,b$ columns before this
multiplication are each at most $r(32\pi)8/\ell_*$, and the $v$
column is unchanged. The resulting operator norm error is at most
$2\sqrt2(32\pi)8/\ell_*<1/100$. No smallness in the $r$ column is
necessary.

At $t=1$ work on $[-1,1]^3$, keeping the exterior horizontal as an
atlas. On each coordinate $z_i$ use the walls of half-width
$\ell_i/32$ at fractions $1/4$ and $3/4$ of the interval. On
$x_i\ge0$ the lower wall gives $d_i=-1/2$ and the chart is $-E$.
On $x_i\le0$ the upper wall gives the same chart. Thus split the
cube only at $x_1=0$ and use these two $r$ walls. The exterior
faces are prescribed horizontal. The sole inner face is the square
$x_1=0$, with both $r$ walls inherited. Split it at $x_2=0$ and
use the two $a$ walls. The inner edge $x_1=x_2=0$ inherits both
$r$ walls and both $a$ walls. Split it at $x_3=0$ and use the two
$b$ walls. The remaining centre requires just the time product of
the horizontal atlas. There are no further graph deformations.
This proves the count $2+2+2=6$. Product collars at the centre
planes and the exterior follow from the plateaus of $\theta$ and
the boundary rule. Each outer facet has a horizontal product
of positive width on the inside. Together with the horizontal
exterior this gives an open cover also at corners, without a
rectangular-grid assumption on the exterior. It includes infinity.

The order from the original rotation to the horizontal atlas is
the angle deformation, the replacement of $x$ by $\theta(x)$,
the centre shift, and the two halves of the cube filled on a
common prism time. Within this prism time all lower central
faces use the same time. Give the first three deformations
the time profile of the main construction. In the reverse order
one may give each of the four stages one sixth of the action
time and use the final third for translation.

\subsection{Conjugation on the cube boundary}\label{tinyC}

Start with $w\in\mathcal Q$ and $x=F_{3/4}(w)$, before normalization.
For each index $i\in\{1,2,3,4\}$ put
\[
       T_i(x)=(1-x_i^2)x+x_i^3e_i .
\]
This keeps component $i$ and multiplies the other components by
$1-x_i^2$. Interpolate between $T_1,T_2,T_3,T_4$ as functions of
$r$ by the wall rule \eqref{levels} with $N=4$, holding $T_i$
on the band of half-width $\Delta/4$ about the $i$th level in this
order. Call this $T(r,x)$. Deform $x$ to $T(r,x)$ linearly,
normalize, apply $H_C$ and act on $E$. Every vector to be
normalized has length at least $3/8$, since $1\le|x|\le2$ and
\[
        x\cdot T_i(x)\ge1-x_i^2+x_i^4\ge3/4.
\]
The scalar product bound persists by convexity for both interpolations.
All these maps are odd before applying $H_C$. The vertical derivative
has radial row $(1,0,0,0)$ in the rotating radial frame. The other
three columns are the ordinary angular columns in rotated coordinates,
so invertibility holds. The original saturated coordinates give
normal products on all faces for every $r$ and deformation time.

There is no top subdivision. On the facet $w_i=\pm1$ the $i$th
$r$ wall has normalized vector $\pm e_i$, independently of the
other base coordinates. More generally, each face inherits the walls
of \emph{every} original fixed coordinate. To estimate the
last slice, let $\mathrm{pr}_i=e_ie_i^{\mathsf T}$ be coordinate projection. Then
\[
 DT_i=\mathrm{pr}_i+(1-x_i^2)(\id-\mathrm{pr}_i)-2x_i(x-x_i e_i)e_i^{\mathsf T}.
\]
The diagonal part has norm one and the rank-one term has norm
at most $2\sqrt3$. Using $\|DT_i\|\le1+2\sqrt3<5$,
normalization and the derivative bound for $H_C$, we obtain
\[
 \|P_a\|,\|P_b\|\le 2\cdot 2\cdot(8/3)\cdot5\cdot(16/3)<285.
\]
The factors, in order, bound the inverse angular derivative times
the radius, the conjugation derivative, normalization, $DT_i$, and
the saturated vector in unit base coordinates.
Indeed $D_sK$ is tangent to the output sphere. Its inverse image
under $D_{(r,a,b,v)}K$ has zero radial component even when the
radial column has a large tangential part.

\paragraph{Twelve walls on the squares.}
On each cube coordinate write $s_i=(w_i+1)/2$. Use
\[
 f^+(s)=\beta(4s-1/2),\qquad
 f^-(s)=\beta(4s-5/2),\qquad N_0(s)=(f^+(s)+f^-(s))/2 .
\]
The two functions are constant $1$ on the upper half and $0$ on
the lower half, respectively. All three are constant near $0,1/2,1$
and fix the endpoints. We have $f^+(1-s)=1-f^-(s)$ and
$N_0(1-s)=1-N_0(s)$.
Choose an index $i$ among $1,2,3$ and a sign assignment
$\epsilon$ of product $+1$ to the three remaining indices.
There are twelve such choices. Define
\[
 \begin{split}
 W_i(s)&=N_0(s_i),\\
 W_k(s)&=N_0(s_i) f^{\epsilon_k}(s_k)
             +(1-N_0(s_i)) f^{-\epsilon_k}(s_k),\qquad k\ne i .
 \end{split}
\]
Each vector $W=W^{i,\epsilon}$ preserves all faces and satisfies
$W(1-s)=1-W(s)$. Interpolate these twelve vectors in lexicographic
order (minus before plus) on the $a$ interval by the same wall rule,
now with $N=12$. Use the graph deformation \eqref{graph} on the
whole $2$-skeleton with this interpolated $W$. Every incident square
uses the same ambient formula, and the two fixed endpoints of any
square stay fixed. Hence its inherited radial walls are preserved
during the entire deformation. At a common edge this argument applies
to all three fixed endpoints. The normal product property persists
throughout at old edges by the endpoint plateaus and the old collars.
The last slice is a normal product also at every new dividing line.

Divide both free axes of every original square into halves.
On a resulting square take $i$ to be the smaller of the two
fixed indices. It belongs to $\{1,2,3\}$. If $s_i=1$, prescribe
$\epsilon_k=+$ for an upper free half and $-$ for a lower one.
If $s_i=0$, reverse those two signs. The remaining sign is
uniquely determined by the product condition. At that wall the
whole small square maps to a corner, hence is horizontal.
Opposite squares use the same wall. Give each edge all the wall
labels of its incident small squares and all original radial
walls of its smallest original face. Use the corresponding union
at vertices. These assignments are nested.

For the vertical estimates, the diagonal part of $D_sW$ has norm
at most $8$. The remaining entries lie in the anchor column.
Each has absolute value at most $4$, since $|N_0'|\le4$
by disjointness of the two transition intervals and
$|f^+-f^-|\le1$. Thus $\|D_sW\|\le8+4\sqrt3<20$.
Convexity preserves this bound during interpolation at fixed
height. In normalized coordinates of each new square the bound is
$10$. The graph estimates in \eqref{rows} therefore give
\[
 \mu_2\le4\sqrt2\cdot13\cdot285/\ell_*<1/40,\qquad
 R_b\le 10\cdot285/(1-1/40)<3000 .
\]

\paragraph{Two walls on each edge.}
Orient each resulting edge away from the midpoint of its original
free axis. Opposite edges have identical local coordinates in this
convention. Use the original two steps $f^+,f^-$ in this local
coordinate with $N=2$ on the $b$ interval. Both fix endpoints.
They preserve the inherited walls because they map the edge into
itself and a protected strip is horizontal there for the input chart.
For the present formulas the input chart is independent of the
edge coordinate on each protected strip. The deformation leaves
the vertices fixed. We have $\mu_1\le4\cdot3\cdot3000/\ell_*<1/25$.
Split each edge into halves. Each half has a stationary wall.
Use increasing coordinates on all facets and small squares.
The antipode reflects each such coordinate. The clamping profile
commutes with this reflection and the inward time is unchanged.
The prism rule now applies back up the three levels. Its cutoff
lists and the chosen walls are antipodally invariant, as are the
boundary projections and the inward times.

There are eight original facets, 24 original squares and 32 original
edges. The new squares number $24\cdot4=96$. The edge count before
the last split is $32\cdot2+24\cdot4=160$, including four new
interior edges per original square. Thus the number of prisms for
$H_C$ after the free antipodal identification is
\[
                 (8+96+2\cdot160)/2=212.
\]
Reverse both concordances. For $H_C$ pull back from $\mathcal Q$
and correct the spherical map as in Section~\ref{ends}.
For $H_L$ the reversed stages already give the required map on
$S^3$. Then use the common inverse branch of $E$, translation,
composition and radial substitution of Section~\ref{ends}. This
gives the claimed total of 218 for $\SO(4)$. No claim of optimality
is made.

\subsection{Determinants in the shorter construction}

Use the same chart conventions as for the main determinant
estimate. During the prism filling for $H_L$ use the identity in
box coordinates on the horizontal exterior and prescribed outer
faces. On their overlap with the bottom, $-E$ differs from this
chart by a fixed local diffeomorphism.
On the left the wall half-widths are one thirty-second
of the corresponding lengths. Thus the three compression factors
are bounded below by $1/2048,1/512,1/128$. For conjugation the
numbers of walls are $4,12,2$, giving $1/2560,1/1664,1/96$.
On the left the angular error estimate gives a singular value
factor of at least $99/100$ in each of the three angular directions
after division by the rotated angular differential. The radial
row is unchanged. For conjugation the radial stage has determinant
factor one. As before each compression and graph substitution
occurs at most once in any branch. A common absolute lower bound
in these box charts is therefore
\[
 c_{218}=\frac{\sqrt3}{4}
  \min\left\{
   \frac{(99/100)^3}{2048\cdot512\cdot128},
   \frac{(39/40)(24/25)}{2560\cdot1664\cdot96}
      \right\}.
\]
The inverse branch and radial substitution give the full-fibre
bound $c_{218}\varepsilon^4(1+|y|^2)^{-3}/4$ as before.
This estimate is for exact derivatives.

\section{Escape of the time transport}\label{escape}

In every rank $q\ge2$, \cite[Proposition~2.2]{K4} rules out
Ehresmann completeness for smooth rotation concordances.
Remark~2.3 there also rules out an atlas of orientation-preserving affine
transitions in the smooth rank-four ball problem with end collars.
We now restrict the base paths to time segments at fixed $g$.
We prove simultaneous escape and a Hausdorff measure bound,
and determine the sharp integral threshold for radial growth.
Here a solution means a $C^2$ foliation on $G\times I\times\R^4$
transverse to the fibres over $G\times I$, with leaves $y=c$ and
$g^{-1}y=c$ on the slices $t=0$ and $t=1$, respectively.
We impose no product collar condition. In a transverse chart write
\[
 V(g,t,y)=-(D_yK)^{-1}\partial_tK .
\]
This is a globally defined $C^1$ vector field in the fibre, since
a fixed chart transition cancels out. A transport for $a\in\R^4$
of sign $+$ solves $\dot y=V(g,t,y)$ from $y(0)=a$ towards
$t=1$. For sign $-$ it starts at $y(1)=ga$ and runs backwards.
The group element $g$ stays fixed. Write $U^\pm_a$ for the open
sets of parameters where the respective solutions reach the other
end and $E^\pm_a=G\setminus U^\pm_a$. Failure to reach the end
forces $|y|$ to tend to infinity at the maximal time of existence
in the chosen direction. Indeed a bounded subsequence would
give a compact set of initial conditions with a common local
existence time. The escape can occur at the opposite endpoint,
except when the solution is a product on time collars.

\begin{theorem}\label{fourfail}
Choose up to four vectors $a_i\in\R^4$ and, independently, a
direction $\sigma_i$ for each. There exists $g\in G$ for which
all the indicated transports escape. For $1\le k\le 3$ choices,
the intersection of the $k$ escape sets has positive
$(6-k)$-dimensional Hausdorff measure in any smooth Riemannian
metric on $G$. For four choices the conclusion is nonemptiness.
\end{theorem}

\begin{proof}
We apply the frame homotopy of \cite[Proposition~2.2]{K4}
to individual time segments where the transport exists.
First we show that each inclusion $U^\pm_a\hookrightarrow G$
is null-homotopic. For forward transport from $b$ write
$\Psi(g,t,b)$ for the value at time $t$. Around each
$(g_0,a)$ with $g_0\in U^+_a$, there is an open product on which
\begin{equation}\label{endpointgerm}
                      g^{-1}\Psi(g,1,b)=h(b)
\end{equation}
for one local diffeomorphism $h$. In fact, subdivide the compact
trajectory at $(g_0,a)$ into finitely many closed pieces covered
by foliation charts. Choose a fixed transition at each joint.
At the final end use coordinates $(g,b')$ with $y=gb'$.
On a small product in that slice the last chart is constant
in $g$ for fixed $b'$, since the plaques there are the prescribed
graphs. Thus it has the form $\phi_1(g^{-1}y)$, with $\phi_1$
a local diffeomorphism by vertical invertibility. The first
chart similarly restricts to $\phi_0(y)$. This uses only the
end slices. On a smaller open product the same charts and
transition germs apply by continuous dependence. Along each
piece the chart value is constant. Composition gives
\eqref{endpointgerm}. The uniformity in $b$ is essential here.

It follows that $A(g)=g^{-1}D_b\Psi(g,1,a)$ is locally constant.
The matrices $D_b\Psi(g,t,a)$ give a homotopy from the identity
to $gA(g)$ in $\mathrm{GL}^+(4,\R)$, since each flow map is
locally invertible. Join $A$ to the identity separately on the
open components of $U^+_a$ and apply the polar retraction to
$G$. This proves the assertion in the forward direction. The
substitution $(g,t,y)\mapsto(g^{-1},1-t,g^{-1}y)$ interchanges
the roles of the ends and gives the backward assertion.

We use the cup-length lower bound for Lusternik--Schnirelmann
category \cite{CLOT} in its relative cohomology form.
Let $u:X\to G$ be continuous.
If $\alpha_1,\ldots,\alpha_k$ have positive degrees and
$u^*(\alpha_1\cdots\alpha_k)\ne0$, then
\[
                u(X)\cap\bigcap_{i=1}^{k} E^{\sigma_i}_{a_i}
                   \ne\varnothing .
\]
Indeed, $u^*\alpha_i$ vanishes on the open set
$u^{-1}U^{\sigma_i}_{a_i}$. It therefore lifts to relative
cohomology for that set. The sets are open, so excision applies
at each step of the relative cup product. This lifts the full
product to a class relative to their union. Hence the union
cannot be all of $X$.

Use coefficients in $\mathbb F_2$. The trivialization in
Section~\ref{ends} gives a diffeomorphism
\[
 S^3\times\mathbb R P^3\longrightarrow G,\qquad
                  (a,[u])\longmapsto L_a H_C(u).
\]
The classes $x$ of degree one from the second factor and $z$
of degree three from the first have $x^3z\ne0$, by the
cohomology of real projective space and the product formula.
This proves the assertion for four transports. For $k\le3$
use $x^k$ on $P_k=\{1\}\times\mathbb R P^k$ in this product.
Every left translate of $P_k$ still detects $x^k$ since $G$ is
connected. Thus for $F=\bigcap_i E^{\sigma_i}_{a_i}$ one has
$FP_k^{-1}=G$. If $\mathcal H^{6-k}(F)=0$, cover $F$ by balls
of radii $0<r_j<1$ with $\sum_j r_j^{6-k}$ arbitrarily small.
For each $j$ the compact smooth manifold $P_k$ is covered by
at most $Cr_j^{-k}$ balls of radius $r_j$. Multiplication by
the inverse is Lipschitz on the compact product. The image of
$F\times P_k$ would have zero six-dimensional measure, a
contradiction.
\end{proof}

\subsection{The growth threshold}

For a sign $\sigma=\pm1$ define the maximal outward speed
in the corresponding direction of time by
\[
 M_{g,\sigma}(r)=\max_{0\le t\le1,\ |\omega|=1}
                \max\{0,\sigma\,\omega\cdot V(g,t,r\omega)\}.
\]
\begin{proposition}\label{growth}
For every $g\in E^\sigma_0$,
\begin{equation}\label{integralgrowth}
                   \int_0^\infty\frac{dr}{M_{g,\sigma}(r)}\le1 .
\end{equation}
The same $g$ may be chosen for both signs. Conversely, for any
smooth positive nondecreasing $f$ on $[0,\infty)$, constant
near zero and satisfying $\int_0^\infty dr/f(r)<\infty$,
one can choose a smooth solution and a constant $C>0$ with
$|V(g,t,y)|\le C f(|y|)$ everywhere. For that solution there
are a single $g_*$ and $c_{\rm low}>0$ such that
$M_{g_*,\sigma}(r)\ge c_{\rm low} f(r)$ for both signs and every
$r\ge0$.
\end{proposition}
\begin{proof}
In elapsed time along the chosen direction the derivative of
the radius is bounded above almost everywhere by $M_{g,\sigma}$
at that radius. Integrate the derivative of a primitive of
$1/(M_{g,\sigma}+\eta)$ along the radius up to the first hitting
time of $R$. This gives an upper bound of one. Let $R\to\infty$
and $\eta\downarrow0$ by monotone convergence. The maximum is
locally Lipschitz in $r$, uniformly on compact intervals, so
it cannot vanish even at a single radius if
\eqref{integralgrowth} holds. Apply Theorem~\ref{fourfail}
with $k=2$, both vectors zero and opposite signs.

Start with the smooth solution of Theorem~\ref{main} on all of
$\R^4$, after its final radial substitution. Denote its field
and maximal speeds by $V$ and $M_{g,\sigma}$. Choose
$g_*\in E^+_0\cap E^-_0$ as above for this solution.
By \eqref{integralgrowth} and the local Lipschitz argument above,
both maxima are positive at every radius in $[0,1]$, including
the endpoints. By compactness they have a common positive lower
bound there.
Restrict this solution to the open unit ball and put
\[
 c=\left(\int_0^\infty\frac{ds}{f(s)}\right)^{-1},\qquad
 \rho(r)=c\int_0^r\frac{ds}{f(s)},\qquad
 \Phi(r\omega)=\rho(r)\omega .
\]
Pull that restriction back by $\Phi$.
This rotation-equivariant diffeomorphism is linear near zero.
The prescribed end charts are recovered by fixed postcomposition.
Its radial derivative is $c/f(r)$ and its tangential stretching
is $\rho(r)/r\ge c/f(r)$. The original field is bounded on the
closed unit ball. Applying $(D\Phi)^{-1}$ gives the desired upper
bound. Moreover the new maximal speed is exactly
\[
 \widetilde M_{g,\sigma}(r)
       =c^{-1} f(r)\,M_{g,\sigma}(\rho(r)).
\]
For $g=g_*$ use the strictly positive minimum of the two original
maxima on $[0,1]$. This proves the lower estimate.
\end{proof}

Indeed, a positive continuous global bound $|V|\le f(|y|)$
implies $\int_0^\infty dr/f(r)\le1$ by choosing $g\in E^+_0$
and using $M_{g,+}\le f$. Sharpness concerns integrability
of $1/f$, without optimizing constants. Thus growth bounded
by $r\log r$ at infinity is impossible, whereas a bound of order
$r(\log r)^{1+\lambda}$ is possible for every $\lambda>0$. These
statements concern the field in the given Euclidean coordinates.
They specify no rate along an individual escaping trajectory.
The change by $\Phi$ is optional. The determinant estimate of
Theorem~\ref{main} concerns the original radial map.

\section*{Evaluation and verification}

For a local evaluation, first factor $g^{-1}=L_\alpha\kappa$.
Follow the relevant half of the assembly in Section~\ref{ends}
with input $R(y)$. Use the stages of Section~\ref{shorter} in
reverse order. For $H_C$ these involve the edge steps $f^\pm$,
the square maps $W^{i,\epsilon}$ and the radial map $T(r,x)$.
Only this factor uses the pullback from $\mathcal Q$ and the
spherical correction. For $H_L$ the filling is followed by undoing
the centre shift, the substitution of $\theta$ and the angle
deformation. Within a prism follow a single chain of faces as in
Section~\ref{symmetry}, using the walls of Section~\ref{shorter}.
On a side use its own inherited list. Differentiate the resulting
composition on that patch. On an overlap, compare the two maps
$V=-(D_yK)^{-1}\partial_tK$ and $-(D_yK)^{-1}D_gK$
in the original fibre coordinates. These test the time and group
directions respectively. A fixed postcomposition cancels in both.

For example, rotate the first two coordinates by $\pi/2$ and
fix the last two. At $y=(1,2,-1,0)$ one has $\alpha=-\mathbf i$ and
$\kappa y=(1,2,0,-1)$ in the basis $(1,\mathbf i,\mathbf j,\mathbf k)$. The prescribed
end values are $y$ and $\alpha(\kappa y)=(2,-1,-1,0)$.
A time plot at a fixed fibre point does not trace a leaf.

The determinant can be computed by multiplying the diagonal
factors of the individual compressions before taking a final
small determinant. This avoids some large cancellations in the
full chain rule. Neither evaluation in floating point nor a finite
set of sample points certifies the derivative bounds. The proof
uses the inequalities on the full boxes.

\end{document}